\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace,booktabs}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={A single-exponential dimension bound for PPT states of maximal Schmidt number},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\SN}{SN}
\DeclareMathOperator{\Tr}{Tr}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries A single-exponential dimension bound for PPT states\\of maximal Schmidt number\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 3 January 2027
\end{center}

\noindent\textbf{Abstract.}
For every $d\ge3$ we construct a state with positive partial transpose
on $\C^d\otimes\C^n$ with Schmidt number $d$ and transposed Schmidt
number two using $n\le d^{O(d^2)}$ columns. This replaces the
iterated exponential bound in the existence theorem of Wu and Peng.
We estimate a single row relation in all directions at once. A random
choice of lengths keeps the cost of each incoming face close to its
minimum, and a partition of row permutations allows each face to
be used in as many groups as there are rows. For $n$ above a second
threshold of size $\exp(O(d^2\log^2 d))$ the construction tolerates
arbitrary Hermitian perturbations of Frobenius norm at most $n^{-61}$.
In three and four rows, matching simplices of different degrees
reduces the sufficient widths from $66$ to $62$ and from $2184$
to $1498$, respectively.

\section{The dimension of the second factor}

A vector on $\C^d\otimes\C^n$ is a $d$ by $n$ matrix $X$ in
the standard product basis. Its Schmidt rank is its matrix rank.
For a positive semidefinite operator $R$, the Schmidt number
$\SN(R)$ is the least $k$ for which $R$ is a sum of outer products
$XX^*$ of vectors of Schmidt rank at most $k$. In this notation
$X$ in an outer product is vectorized and need not be normalized.
Write $\mathcal S_k$ for the cone of such sums. In particular
$\mathcal S_1$ is the separable cone. A state has trace one, and
we call it PPT if $R^\Gamma\succeq0$, where $\Gamma$ transposes
the first factor. How many columns suffice for a PPT state of
Schmidt number $d$?

Johnston and Lovitz~\cite{JL} obtain Schmidt number at least $d-1$
in $3d-4$ columns. For the last step to $d$, the question already
arises with three rows, as asked by Krebs and Gachechiladze~\cite{KG}.
Wu and Peng first gave a construction with $3$ rows and $1524$
columns~\cite{WP3}. In their subsequent work~\cite[Theorem~1]{WP}
they proved existence for every $d\ge3$, even with
$\SN(R^\Gamma)=2$. This is the smallest possible value for an
entangled PPT state, since $\Gamma$ preserves separability in both
directions. Their explicit general bound iterates an exponential
update $d-2$ times. We give a single-exponential bound and control
the precision required to attain the two Schmidt numbers.

A Hermitian operator $J$ is $k$-block-positive if its quadratic
form is nonnegative on matrices of rank at most $k$. We say
\emph{strictly} if the value is positive at every such nonzero
matrix. This is the dual test for $\mathcal S_k$ under the trace
pairing. The cone is closed since its trace-one slice is the convex
hull of a compact set. An operator $J$ with negative pairing
against a PPT state is indecomposable if it is block-positive.
Indeed a sum of a positive operator and the partial transpose of a
positive operator has nonnegative pairing with every PPT state. We use $\|\cdot\|_F$ for the Frobenius norm.

\begin{theorem}\label{th:main}
For $d\ge3$ there are explicit integers $N(d)\le N_+(d)$ with
\[
        N(d)\le d^{O(d^2)},\qquad
        N_+(d)\le\exp(O(d^2\log^2 d)).
\]
For every $n\ge N(d)$ put $\nu=\max\{n,N_+(d)\}$. There exist
a real rational state $\rho$ on $\C^d\otimes\C^n$ and a real rational
strictly $(d-1)$-block-positive witness $\widehat J$ such that
for every Hermitian $E$ with $\|E\|_F\le\nu^{-61}$, the operator
$A=\rho+E$ satisfies
\[
 A\succ0,\quad A^\Gamma\succ0,\quad
 (\SN(A),\SN(A^\Gamma))=(d,2),\quad \Tr(\widehat J A)<0 .
\]
Both matrices $\rho,\widehat J$ are computable in time polynomial
in $n$ and require $O(\log\nu)$ bits per entry. For $n\ge N_+(d)$
the radius is $n^{-61}$ and the bit bound is $O(\log n)$.
\end{theorem}

\begin{theorem}\label{th:finite}
For $d=3$ and $n\ge62$, and for $d=4$ and $n\ge1498$, there
are real rational $\rho,\widehat J$ with the conclusions of
Theorem~\ref{th:main} at $E=0$.
\end{theorem}

The previous bounds are $66$ and $2184$~\cite[Theorem~2]{WP}.
The minimum of $66$ proved there for a three-row family uses a
common degree and a prescribed identification of the faces. We
vary both. The least possible width among all PPT states remains
undetermined by these bounds.

\subsection{Why one needs a near-sharp estimate on every face}

The starting point is the construction of Wu and Peng~\cite{WP}.
Many cells of the matrix read the same variable, up to a scale.
If the rows are dependent, a single linear relation holds in every
column. In a group of columns indexed by lattice points $s$ this
takes the form
\[
                  a_0 f(s)+\sum_{i=1}^{d-1}a_i f(s-e_i)=0 .
\]
The incoming faces supply the data just outside the group. If the
relation is $f(s)=f(s-e_i)$, a constant on that face propagates
through the whole group. Thus controlling one unit of interior
mass requires at least one unit of weight on \emph{each} face.
Even if $d$ groups share each face, the resulting expense is
already $(d-1)/d$ per group. A fixed multiplicative loss in the
estimate would consume the entire saving for large $d$.

The recursive estimate in~\cite[Section~3]{WP} chooses lengths
one direction at a time. Instead, we choose all lengths independently.
After fixing the lengths transverse to a face, the incoming data
on that face have a fixed cost while its own length varies.
A Fourier estimate is cheap when one direction dominates. Several
directions can compete, but a given face needs the more expensive
estimate at just one of its lengths. The geometric distribution
in Section~\ref{sec:box} pays for that length out of the unused
longer ones. We control the number of sites by discarding boxes
of excessive volume. The matching in Section~\ref{sec:groups}
and the witness construction in Section~\ref{sec:stability}
then turn these estimates into a dimension and a perturbation bound.
The separate finite constructions in Section~\ref{sec:finite}
use only the common framework of Section~\ref{sec:common}.

\section{A quantitative form of the shared-label construction}\label{sec:common}

We first record an estimate for the interior of a Schmidt number cone.
It will let us make a perturbation whose size depends on the row
dimension and the smallest eigenvalue of a local block. The number
of columns will not enter this estimate.

\begin{proposition}\label{prop:reserve}
Suppose that $1\le r<k\le d$, that $A\succeq \lambda I$ on
$\C^d\otimes\C^n$ with $\lambda>0$, and that $\SN(A)\le r$.
Then
\[
               A-\frac{k-r}{d}\lambda I\in\mathcal S_k .
\]
\end{proposition}

\begin{proof}
Write $A=\sum_\ell x_\ell x_\ell^*$ with the $x_\ell$ of
Schmidt rank at most $r$. Take a $k$-block-positive operator $J$
and a projection $P$ onto any $k-r$ coordinate rows, including
all their columns. Write $H=PJP$ on $\operatorname{ran}P$.
Every vector in $\operatorname{ran}P+\C x_\ell$ has Schmidt rank
at most $k$. Thus $H\succeq0$ and
\[
 x_\ell^*JP H^\dagger PJx_\ell\le x_\ell^*Jx_\ell ,
\]
where $H^\dagger$ is the inverse on the range and zero on the
kernel. Indeed, insert $x_\ell-H^\dagger PJx_\ell$ in the
nonnegative quadratic form on that subspace. Summing over $\ell$
and using $PJ^2P\succeq H^2$ on $\operatorname{ran}P$ gives
\[
 \Tr(JA)\ge\Tr(H^\dagger PJAJP)
 \ge\lambda\Tr(H^\dagger PJ^2P)
 \ge\lambda\Tr H .
\]
The mean of $\Tr H$ over the subsets of rows is
$(k-r)\Tr J/d$. The result follows by duality.
\end{proof}

\subsection{Labels, scales and partial transposition}

We use the monomial construction of Wu and Peng~\cite[Section~2]{WP}.
We give the hypotheses needed to match faces of different types
and to keep a quantitative margin after partial transposition.

Index the columns by pairs $(c,b)$, where $c$ denotes a group.
For each $c$ choose distinct vectors $\beta_c(b)\in\Z^d$, a bijection
$\sigma_c$ of the physical rows $0,\ldots,d-1$ onto the local rows,
and nonnegative integers $h_c(i)$. Let $\epsilon_i$ denote a standard
basis vector in $\Z^d$. In the cell of row $i$ and column $(c,b)$
read the local site
\[
                 s=\beta_c(b)-\epsilon_{\sigma_c(i)}.
\]
Within a group, two cells have the same label exactly when their
sites agree. A label used in more than one group must occur in a
single cell of each of its groups. For any such pair of occurrences
in distinct groups $c,c'$ and physical rows $i,j$ require
\begin{equation}\label{eq:cross}
       h_c(j)+h_{c'}(i)-h_c(i)-h_{c'}(j)\ge 1 .
\end{equation}
This implies $i\ne j$, so each label occurs at most $d$ times,
including for labels confined to one group.

Let $\mathcal L$ be the set of labels and take powers
$m_\ell\in\Z_{\ge0}$ satisfying $m_\ell=\|s\|^2$ at every reading,
with one allowance. At a site appearing only once in its group
we may increase $m_\ell$ to any integer at least $\|s\|^2$.
The latter freedom matters when the sites identified across
groups have different lengths.
For $T>1$ and $q>1$ put
\begin{equation}\label{eq:operator}
 (Vf)_{i,(c,b)}=T^{h_c(i)}f_\ell,\qquad
 R=V\diag(q^{2m_\ell})V^*,\qquad
 \lambda=1-q^{-4},
\end{equation}
where $\ell$ is the label read in that cell. Columns of $V$ have
disjoint supports and norm at least one. In particular $V^*V\succeq I$.

\begin{lemma}\label{lem:ppt}
Suppose $q^{2\max m_\ell}\le 2$ and $T>8d^3/\lambda$. Then
\[
                  R^\Gamma-\frac{\lambda}{2d}I\in\mathcal S_2 .
\]
\end{lemma}

\begin{proof}
Let $D$ be the diagonal matrix with entry $T^{-h_c(i)}$
in the indicated cell. Write $DR^\Gamma D=A+E$, where $A$ is the
block diagonal part by column group. The operation $D$ on one group
acts on the row factor alone, although the full $D$ need not be local.

We show that $A$ is separable and $A\succeq\lambda I$.
First use $m_\ell=\|s\|^2$ within each individual block. Before
partial transposition the scaled block is the second moment of
the product vector with entries
\[
               z_{\sigma_c(i)}^{-1}z^{\beta_c(b)},\qquad
 z_j=\exp(g_j+\mathrm i\theta_j),
\]
where the $g_j$ are independent real centered Gaussians of variance
$\log q$ and the $\theta_j$ are independent uniform phases, independent
of the $g_j$. Indeed phases enforce equality of sites, and
$\mathbb E |z^s|^2=q^{2\|s\|^2}$. Conjugating the row factor
gives the transposed block. Closedness of the separable cone
justifies taking the expectation.

After transposition two cells in this group couple exactly when
$\gamma=\beta_c(b)+\epsilon_{\sigma_c(i)}$ agrees. For each
$\gamma$ there is at most one cell with a specified local row.
Divide each row and the corresponding column of this block by
$q^{\|s\|^2}$ at that cell. The diagonal becomes one. Within a
fixed $\gamma$, distinct local rows $a,b'$ give the exponent
\[
 2\|\gamma-\epsilon_a-\epsilon_{b'}\|^2
 -\|\gamma-2\epsilon_a\|^2-\|\gamma-2\epsilon_{b'}\|^2=-4 .
\]
Hence the resulting matrix dominates $(1-q^{-4})I$.
Undoing this division preserves the lower bound. Increasing the
powers at the permitted sites adds a nonnegative diagonal matrix,
which is separable.

An off-block entry from a common label has modulus
$q^{2m_\ell}T^{h_c(i)+h_{c'}(j)-h_c(j)-h_{c'}(i)}\le2/T$
by \eqref{eq:cross}. In any row of $E$ there are at most $d(d-1)$
such terms. To count them, fix the column index of the first cell
after transposition. There are $d$ choices of its old physical row,
and each resulting label has at most $d-1$ other readings.
Consequently the absolute row sums are less than $\lambda/(4d)$.

Apply Proposition~\ref{prop:reserve} on each block to obtain
$A-\lambda I/d\in\mathcal S_2$. Conjugation by $D^{-1}$ preserves
this conclusion on the direct sum, since each block uses a local
factor. Also
\[
             \frac{\lambda}{d}I+E-\frac{\lambda}{2d}D^2
\]
is diagonally dominant with nonnegative diagonal. Such a Hermitian
matrix is a sum of rank-one terms supported on at most
two coordinates each. For each off-diagonal
pair use the positive two-by-two matrix having the given pair
and both diagonal entries equal to its modulus. What remains is
nonnegative diagonal. Each of these vectors remains supported on
at most two coordinates under $D^{-1}$. Adding the two conjugated
parts proves the claim.
\end{proof}

\subsection{A common row relation}

For real label weights $w_\ell$ put
\begin{equation}\label{eq:witness}
 V^+=(V^*V)^{-1}V^*,\qquad
 J=(V^+)^*\diag(w_\ell+\delta_\ell)V^+ +\mu(I-VV^+)
\end{equation}
with nonnegative corrections $\delta_\ell$ and $\mu>0$. If
$X=Vf+Y$, where $f=V^+X$ and $Y$ is orthogonal to the range of $V$,
then
\begin{align}
 \langle X,JX\rangle
     &=\sum_\ell(w_\ell+\delta_\ell)|f_\ell|^2+\mu\|Y\|_F^2 ,
       \label{eq:pairX}\\
 \Tr(JR)&=\sum_\ell(w_\ell+\delta_\ell)q^{2m_\ell} .
       \label{eq:pairR}
\end{align}
A matrix $X$ of rank less than $d$ has a row relation
$\sum_i \xi_i X_{i,\cdot}=0$ with $\|\xi\|_\infty=1$.
In group $c$, normalize by
\[
 M_c=\max_i |\xi_i|T^{h_c(i)}\ge1,\qquad
           a_{\sigma_c(i)}=\xi_i T^{h_c(i)}/M_c .
\]
Discard coefficients of modulus less than $\tau\in(0,1)$, with
$T>\tau^{-2}$. The maximum modulus is still one.
A shared label is retained at most once. In fact retaining both
readings in \eqref{eq:cross} implies
\[
 |\xi_i|T^{h_c(i)}\ge\tau|\xi_j|T^{h_c(j)},\qquad
 |\xi_j|T^{h_{c'}(j)}\ge\tau|\xi_i|T^{h_{c'}(i)} .
\]
Multiplying gives $\tau^2\le T^{-1}$, a contradiction.

At each site use the value $f_\ell$, except that at a discarded
reading designated as a boundary (a site used once locally) we may set it to zero.
The residual $r_c(b)$ in the resulting local row relation satisfies
\begin{equation}\label{eq:resbound}
 |r_c(b)|\le
 \sum_i |Y_{i,(c,b)}|+
                  \tau\sum_i|f_{\ell(i,c,b)}| .
\end{equation}
This follows by subtracting the original relation divided by $M_c$.
The estimates for this residual will differ on boxes and on
simplices.

\section{A diagonal estimate for a row relation}\label{sec:box}

Throughout this section $d\ge 2$. Put $p=d-1$ and let $e_i$ be the $i$th coordinate step of
$\mathbb Z^p$, $1\le i\le p$. We work on a finite downward closed
set $Q\subset\Z_{\ge0}^p$. Thus if $0\le t_i\le s_i$ for all $i$
and $s\in Q$, then $t\in Q$. Its incoming face $F_i$ consists
of $s-e_i$ with $s\in Q$, $s_i=0$. Write $y$ for the values of
an array $f$ on $Q$ and $z_i$ for its values on $F_i$.
For weights $w$ on a finite set we write
$w[y]=\sum_s w(s)|y(s)|^2$ and $w^\pm=\max\{\pm w,0\}$.

The construction uses the following parameters.
\begin{equation}\label{eq:scales}
\begin{gathered}
 h=100d,\qquad H=h^3,\quad K=6\lceil\log_2 h\rceil,\quad
 G=1536p,\quad J_0=GK,\quad B=h^{24},\\
 \eta=h^{-10},\qquad \delta=h^{-2},\qquad
 \mathcal D=\{B^j:1\le j\le J_0\},\qquad M=H B^{J_0} .
\end{gathered}
\end{equation}
For a tuple $j\in\{1,\ldots,J_0\}^p$ put
\[
 L_i=B^{j_i},\qquad N_i=HL_i,\qquad
                 D(j)=\prod_i\{0,\ldots,N_i-1\}.
\]
We take
\begin{equation}\label{eq:Q}
                 Q=\bigcup_{\sum j_i\le64pG}D(j).
\end{equation}
A box with all $j_i=G$ is included, and each retained box contains
at most $H^p B^{64pG}$ sites. Thus
\begin{equation}\label{eq:cardQ}
 (H B^G)^p\le |Q|\le J_0^p H^p B^{64pG},\qquad
 \log|Q|=O(d^2\log d),\qquad \log M=O(d\log^2 d).
\end{equation}
The distinction between the two size bounds will matter for stability.

\begin{lemma}\label{lem:diagonal}
There are rational weights $u$ on $Q$ and $v_i\ge0$ on $F_i$,
and a nonnegative rational weight $\mathcal R$ on $Q$, with
$\sum_Q\mathcal R\le d$. The $v_i$ agree after deleting the
fixed coordinate and are invariant under permutations of the
remaining coordinates. The masses satisfy
\[
 \sum_Q u^+\le1,\qquad \sum_Q u\ge1-5/h,\qquad
                     \sum_{F_i} v_i\le1+2/h\quad(1\le i\le p).
\]
For every $a=(a_0,\ldots,a_p)\in\mathbb C^{p+1}\setminus\{0\}$
with $\|a\|_\infty=1$ and every complex array, put
\begin{equation}\label{eq:relation}
           a_0y(s)+\sum_{i=1}^p a_i f(s-e_i)=r(s),
\end{equation}
where $s$ ranges over $Q$. Then with $D_*=h^{12} M^2$ one has
\[
              u[y]\le\sum_i v_i[z_i]+D_*\mathcal R[r].
\]
\end{lemma}

The separate upper bound for every face is nearly optimal. For
$a_0=-a_i=1$ and the other coefficients zero, take $y$ and $z_i$
constant one, and zero data on the remaining faces. This gives $r=0$. Each $v_i$
must have mass at least $\sum u$.

Choose $L_i$ independently in $\mathcal D$ for each coordinate, with
\begin{equation}\label{eq:law}
 \mathbb P(L_i=B^j)=\frac{(1-\rho)\rho^{j-1}}{1-\rho^{J_0}},
 \qquad \rho=1-1/G,\qquad 1\le j\le J_0.
\end{equation} The numbers $|a_i|/L_i$ determine which faces
to use. If only one of these numbers is large compared to the rest,
we solve a scalar recurrence after Fourier transformation in all
other coordinates. If several are large, we pay more for their faces.
The cost of a particular face is measured with weights that do
not involve its own length. With all other lengths
fixed, there is at most one scale at which this face incurs the
higher cost. All longer scales incur zero cost for the face.
There are two potential logarithmic losses. A coordinate
of a typical site may be large compared to its own length. We
use a bound on the sum of the squared relative coordinates, so
that a large coordinate can be paid for by a small one. A tuple
of lengths may also have very large volume. Below we use the
geometric law for individual faces but retain only the tuples in
\eqref{eq:Q} on the private side of the inequality.

\subsection{Weights on one box}

Fix a retained tuple and abbreviate $D=D(j)$. For $0\le t<N_i$ put
\[
 b_i=(1-1/L_i)^{1/2},\qquad
 w_i(t)=L_i^{-1}b_i^{2t},\qquad
 \chi_i(t)=\min\left\{1,\frac{t}{\delta L_i},
                      \frac{N_i-1-t}{\delta L_i}\right\}.
\]
Use zero weights outside these intervals. Set
\[
 W=\prod_i w_i,\qquad W_{-i}=\prod_{j\ne i}w_j,\qquad
 \psi_i(t)=(1+t/L_i)^2.
\]
For $\Omega=\{s\in D\mid\sum_i\psi_i(s_i)\le128p\}$ put
\[
                 U(s)=\1_\Omega(s)\,W(s)\prod_i\chi_i(s_i)^2 .
\]
Write $Z_i=W_{-i}[z_i]$ and $Y_i=W_{-i}[y|_{s_i=N_i-1}]$,
suppressing the fixed coordinate. In particular $Z_i$ depends only
on the other lengths. We have
\begin{equation}\label{eq:weightmass}
 \sum W\le1,\qquad \sum W_{-i}\le1,\qquad
                             1-1/h-3p/h^2\le\sum U\le1 .
\end{equation}
To see the last estimate, extend each geometric law to all
nonnegative integers. A random variable $X_i$ with this law
satisfies $\mathbb P(X_i/L_i>x)\le e^{-x}$ for $x\ge0$.
Thus the first and second moments of $\psi_i(X_i)$ are bounded
by $2!e<6$ and $4!e<66$, respectively, by comparison with a
mean-one exponential variable. By independence and Chebyshev,
\[
 \mathbb P\left(\sum_i\psi_i(X_i)>128p\right)
           \le\frac{66}{122^2p}\le\frac1h .
\]
The loss in each coordinate from tapering the ends and restricting
to $D$ is at most $\delta+1/L_i+\exp(-H+\delta+1/L_i)\le3/h^2$.

If $\max_{i\ge1}|a_i|\le 1/(2p)$, then $|a_0|=1$. The internal
backward readings $y(s-e_i)$ on $s_i>0$ have norm at most
$W[y]^{1/2}$ in the weighted space since $w_i$ decreases. For
the incoming readings the squared norm is $Z_i/L_i$. Thus
\[
 W[y]^{1/2}\le W[r]^{1/2}+\tfrac12 W[y]^{1/2}
                     +\tfrac12\max_i(Z_i/L_i)^{1/2}.
\]
It follows that $U[y]\le 8W[r]+\sum_i Z_i$ since
$L_i\ge2$. We use this directly in the averaging step below.

Otherwise define
\[
 v=\max_{1\le i\le p}|a_i|/L_i,\qquad
           A=\{i\ge1: |a_i|/L_i\ge\eta v\}.
\]
Then $v\ge 1/(2pM)$. Retain the directions in $A$ without a cutoff, and multiply by
$g(s)=\prod_{i\notin A}\chi_i(s_i)$ in the other directions.
For $x=gy$ on $D$, extended by zero off $D$, let
$T_a x(s)=a_0 x(s)+\sum_i a_i x(s-e_i)$ on $\mathbb Z^p$.
On $D$ we have
\begin{equation}\label{eq:resid}
 T_a x(s)=R(s)-\sum_{i\in A} a_i\1_{\{s_i=0\}}g(s)z_i(s-e_i),
 \qquad W[R]^{1/2}\le W[r]^{1/2}+\frac{p\eta v}{\delta} W[y]^{1/2}.
\end{equation}
In the sum an input is used only when the indicator is one.
Indeed for $i\notin A$ there is no incoming term, because $\chi_i(0)=0$.
Besides $g(s)r(s)$, the errors are $a_i(g(s-e_i)-g(s))y(s-e_i)$ for $s_i>0$.
Use $|g(s-e_i)-g(s)|\le1/(\delta L_i)$ and
$w_i(t+1)\le w_i(t)$, then the triangle inequality. Outside $D$
the only terms in $T_a x$ are the outgoing faces $a_i x(s-e_i)$
at $s_i=N_i$ for $i\in A$, because the other cutoffs vanish on
the last slice. For each $i$ define $P_i$ as $W_{-i}$ times
uniform probability in direction $i$ on $D$. The residual bound
also holds with $P_i$ for $i\in A$, since only shifts outside
$A$ occur.

\subsection{A single large direction}

Suppose $A=\{i\}$. We claim
\begin{equation}\label{eq:single}
 U[y]\le(1+1/h)Z_i+\frac{2}{H}Y_i+h^{-2}P_i[y]+D_*P_i[r].
\end{equation}
For scalars $u_{-1},\ldots,u_{N-1}$ satisfying
$c u_t+a_i u_{t-1}=r_t$ for $0\le t<N$, set
$D_r=\sum_t|r_t|/|a_i|$. Then
\[
 |u_t|\le(1-\theta)|u_{-1}|+\theta|u_{N-1}|+2D_r
      \quad\text{if } |c|<|a_i|,\qquad \theta=(t+1)/N.
\]
Indeed with $b=|c|/|a_i|<1$, iteration backwards gives
$|u_t|\le b^{N-1-t}|u_{N-1}|+D_r$ and
$b^N|u_{N-1}|\le|u_{-1}|+D_r$. Use
$b^{N-1-t}\le(1-\theta)b^N+\theta$, interpreting $b^0=1$.
If $|c|\ge|a_i|$, forward iteration gives
$|u_t|\le|u_{-1}|+D_r$. In both cases
\[
 |u_t|^2\le (1+1/h)(|u_{-1}|^2+\theta |u_{N-1}|^2)
                         +4(1+h)D_r^2.
\]

Multiply \eqref{eq:resid} by $\prod_{j\ne i}b_j^{s_j}$ and take
Fourier series transversely at each $t=s_i$. We may use the full
transverse lattice since there are no transverse outgoing terms.
We obtain the scalar recurrence just treated with $N=N_i$,
$c=a_0+\sum_{j\ne i}a_j b_j e^{\mathrm i\phi_j}$ and initial
data given by the transformed $g z_i$. The last value is the
transform of $x$ on the last slice, with the same transverse
damping. Sum against $w_i(t)$, noting that $\sum_t w_i(t)\theta
\le L_i/N_i=1/H$. Integrate in the transverse angles with normalized
Haar measure and multiply by $\prod_{j\ne i} L_j^{-1}$. Since
$D_r^2\le N_i\sum_t|r_t|^2/|a_i|^2$, Parseval bounds the resulting
error by
\[
 4(1+h)\frac{N_i^2}{|a_i|^2}P_i[R]
 \le h^{-2}P_i[y]+D_*P_i[r].
\]
Here $N_i/|a_i|=H/v\le 2pHM$,
$8(1+h)(Hp\eta/\delta)^2\le h^{-2}$ and
$8(1+h)(2pHM)^2\le D_*$. The averaged left side of the scalar inequality dominates $U[y]$,
since the remaining cutoff and truncation only decrease the weights. This proves \eqref{eq:single}.

\subsection{Several large directions}

For $|A|\ge2$ we prove
\begin{equation}\label{eq:several}
 U[y]\le G\sum_{i\in A} Z_i +G e^{-H+1}\sum_{i\in A} Y_i
                                  +h^{-2}W[y]+D_*W[r].
\end{equation}
We give details of the division used in this estimate. On the
unit torus put
\[
              P(z)=a_0+\sum_i a_i b_i z_i.
\]
We avoid any integrability requirement on its reciprocal by perturbing
$a_0$ and then passing to the limit. For almost every $c$ near
$a_0$, $P_c^{-1}$ is integrable, where $P_c$ replaces $a_0$ by
$c$. This follows by integrating $1/|c+w|$ first in the complex
parameter $c$ over a bounded disk, uniformly for bounded $w$.

If $a_i\ne0$ and $F$ is a Laurent polynomial independent of
$z_i$, then on each slice $s_i=t$ the Fourier coefficients of
$z_i^l F/P_c$ have Euclidean norm at most
$\|F\|_2/(|a_i|b_i)$ for every integer $l$. Indeed fix the other
angles. The Laurent coefficients on the circle of
$1/(D_0+a_i b_i z_i)$ are bounded by $1/(|a_i|b_i)$.
For $|D_0|>|a_i|b_i$ expand in nonnegative powers of $z_i$,
and for $|D_0|<|a_i|b_i$ expand in negative powers. The equality case
$|D_0|=|a_i|b_i$ has measure zero by integrability and Fubini.
Now use Parseval in the other angles. For a numerator supported
on $N_i$ slices, the bound in terms of its full $L^2$ norm acquires
the factor $\sqrt{N_i}$ by Cauchy--Schwarz.

Use the Fourier polynomial $\sum_s x(s)b^s z^s$, where
$b^s=\prod_i b_i^{s_i}$. Multiplying by $P_c$ gives the polynomial
of $T_a x$ with the same damping plus the polynomial of $(c-a_0)x$.
Divide by $P_c$ and take Fourier coefficients. Normalize each term
by multiplying by $(\prod_j L_j^{-1})^{1/2}$.
For a coefficient array $F'$ write
\[
      E_i(F')=\sum_{t\ge0}\psi_i(t)^{-1}
                       \sum_{s:s_i=t}|F'(s)|^2 .
\]
The sum of the reciprocal weights over $t\ge0$ is at most
$1+L_i\le2L_i$. Apply the slice bound to the normalized arrays
$F_i^-,F_i^+$ arising from the incoming and outgoing terms in
direction $i\in A$. This gives
\[
 E_i(F_i^-)\le 2b_i^{-2}Z_i,\qquad
 E_i(F_i^+)\le 2 b_i^{2N_i-2}Y_i .
\]
For example the incoming numerator on the slice zero has squared
norm after normalization at most $|a_i|^2 Z_i/L_i$. The outgoing
numerator has the additional squared factor $b_i^{2N_i}$ and uses
$Y_i$ instead of $Z_i$.

Let $F_0$ be the normalized array from the residual and the
perturbation, and let $i_*$ maximize $|a_i|/L_i$. Using $N_{i_*}$
slices gives
\[
 E_{i_*}(F_0)\le \frac{2H}{b_{i_*}^2 v^2}
             (W[R]^{1/2}+|c-a_0| W[x]^{1/2})^2 .
\]
For $s\in\Omega$, Cauchy--Schwarz with weights $\psi_i(s_i)$
on the two directional terms for $i$ and $\psi_{i_*}(s_{i_*})$
on the residual uses total weight at most $384p$. Thus
\[
 U[y]\le384p\left(\sum_{i\in A}(E_i(F_i^-)+E_i(F_i^+))
                                           +E_{i_*}(F_0)\right).
\]
Indeed the sum of these arrays on the box is the damped, normalized
array $x$, which has squared norm on $\Omega$ at least $U[y]$.
Use the preceding bounds and pass to the limit $c\to a_0$ on their
right sides. Since $b_i^{-2}\le2$ and $b_i^{2N_i-2}\le e^{-H+1}$,
the incoming and outgoing coefficients in \eqref{eq:several}
suffice. For the remaining term use \eqref{eq:resid} and
\[
        2GH(p\eta/\delta)^2\le h^{-2},\qquad
        2GH(2pM)^2\le D_* .
\]
This proves \eqref{eq:several}.

\subsection{Averaging with one length free}

\begin{proof}[Proof of Lemma~\ref{lem:diagonal}]
Write $\mathbb E$ for expectation over the independent lengths.
Let $\mathbb E_0$
denote the same expectation with the indicator of
$\sum j_i\le64pG$ inserted, without renormalizing. The discarded
probability is at most $1/h$. In fact $j_i$ is stochastically
dominated by $1+GX$ with $X$ exponential of mean one. Hence
$\mathbb E e^{j_i/(2G)}\le 2e^{1/(2G)}\le4$ and Markov's
inequality gives the bound $4^p e^{-32p}\le 1/h$.

Extend the face data by zero beyond the faces of $Q$, so that
$Z_i$ is defined even on discarded tuples. Set
\[
 \begin{split}
 u[y]&=\mathbb E_0\left(U[y]-h^{-2}W[y]
          -h^{-2}\sum_i P_i[y]-\frac{2}{H}\sum_i Y_i\right),\\
 v_i[z_i]&=(1+2/h)\,\mathbb E Z_i,\qquad
 \mathcal R=\mathbb E_0\bigg(W+\sum_i P_i\bigg).
 \end{split}
\]
These weights are rational,
and every summand defining $\mathcal R$ has mass at most one.
The asserted symmetry follows from the independent identical laws.
By \eqref{eq:weightmass}, the loss of signed mass from one is at most
$2/h+3p/h^2+(1+p)/h^2+2p/H\le5/h$.
The term $2/H$ covers both outgoing costs, since
$G e^{-H+1}\le 2/H$.

In the small coefficient case the estimate before the definition of $v$ suffices.
In the other case, fix $i$ and all lengths other than $L_i$.
If $i$ never belongs to an active set of size at least two, the
charge is always at most $(1+1/h)Z_i$. Otherwise set
$v'=\max_{1\le j\le p,\,j\ne i}|a_j|/L_j>0$. At every tie involving $i$ we have
\[
                 \eta v'\le |a_i|/L_i\le v'/\eta .
\]
Since $B>\eta^{-2}$, at most one $L_i=B^j$ qualifies.
For smaller lengths $i$ is the unique active direction, so its charge is at most
$(1+1/h)Z_i$ by \eqref{eq:single}. For larger lengths it vanishes.
At $B^j$ it is at most $GZ_i$ by \eqref{eq:several}. The data
$Z_i$ are unchanged throughout. A discarded tuple is charged zero. By \eqref{eq:law}, the conditional
expected charge divided by the fixed weight (when positive) is at most
\[
 \frac{(1+1/h)(1-\rho^{j-1})+G(1-\rho)\rho^{j-1}}{1-\rho^{J_0}}
 \le\frac{1+1/h}{1-h^{-6}}\le 1+2/h .
\]
Here $\rho^{J_0}\le e^{-K}\le h^{-6}$. Sum over $i$ and average over the
remaining lengths. The three residual terms are all covered by
$D_*\mathcal R[r]$ after taking expectations.
\end{proof}

\section{Matching all the incoming faces}\label{sec:groups}

For the moment let $d=2^m\ge 2$. We need $d-1$ incoming faces
per group, each of mass close to one, against a private mass
also close to one. Consequently every shared face should occur
in as many groups as possible. Inequality~\eqref{eq:cross} allows
at most $d$. We attain this number for every face, with no row
exponent larger than $d-1$.

\begin{lemma}\label{lem:cliques}
Take $d$ copies of every permutation $h$ of $0,\ldots,d-1$,
so that there are $C=d\cdot d!$ groups $c$, with permutations $h_c$.
The pairs $(c,i)$ with $h_c(i)<d-1$ can be partitioned into
sets of size $d$, each using every physical row once, such that
every two pairs in a set satisfy \eqref{eq:cross}.
\end{lemma}

\begin{proof}
Consider a table in which row $i$ is the permutation used for
the pair whose physical row is $i$. We want the sum of the two
off-diagonal entries in positions $(i,j),(j,i)$ to exceed the sum
of the two diagonal entries. For instance, for $d=4$ we will use
the two tables
\[
 \begin{pmatrix}
 0&1&2&3\\1&0&3&2\\1&0&2&3\\0&1&3&2
 \end{pmatrix},\qquad
 \begin{pmatrix}
 1&0&2&3\\3&1&0&2\\2&3&1&0\\0&2&3&1
 \end{pmatrix}.
\]
The diagonal of the first table supplies the ranks $0,2$, and
that of the second supplies rank $1$.

For each $r=2,4,\ldots,2^m$ running through powers of two, put
$t=r/2$. Write a row index as $i=ar+x$ with $0\le x<r$
and a column index as $j=br+y$. Start row $i$ at the constant
$k_i=ar+t-1$. Add the following increments:
\begin{itemize}
\item In block $a=b$, take $v=(y-x)\bmod r$. For $v=0$ add
zero, for $0<v<t$ add $-v$, for $v=t$ add one and for $t<v<r$
add $r-v+1$.
\item If $a\ne b$, set
$u=(|a-b|-1)r+t+((x+y)\bmod r)$. Add $-u$ for $a>b$ and
$u+1$ for $a<b$.
\end{itemize}
For $i\ne j$ opposite increments add to one, except for
diametrically opposite indices in one block, where they add to two.
In row $i$ the same block supplies $-(t-1),\ldots,-1,0,1,\ldots,t$.
Each earlier block supplies a successive interval of $r$ negative
increments, and each later block supplies a successive interval
of $r$ positive increments. Together these fill
$[-k_i,d-1-k_i]\cap\Z$. Thus all rows are permutations.
They are distinct, since equal rows would violate the strict
cross inequality.

Take all $d!$ simultaneous permutations of rows and columns of
this table, with multiplicity. For fixed $h,i$ with $h(i)=k<d-1$,
the only possible table has $r=2^{1+\nu_2(k+1)}$, where $\nu_2$
counts factors of two. Its diagonal contains $k$ exactly $r$ times.
For each of these source rows there is a unique permutation of
the columns that makes the row equal to $h$. It takes the source
diagonal position to $i$, so the simultaneous row permutation
does exactly what is required. Repeat the entire list for this
$r$ a total of $d/r$ times. Now every desired pair $(h,i)$ has
$d$ occurrences. Assign them bijectively to the $d$ copies of
$h$, independently for each $i$. This preserves the strict
inequalities and gives the partition.
\end{proof}

\subsection{Reading a box}

Use the weights and parameters of Lemma~\ref{lem:diagonal}, and put
\[
 n_0=C |Q|,\qquad e_0=0\in\Z^{d-1},\qquad
 L(s)=(-\textstyle\sum_{i=1}^{d-1}s_i,s_1,\ldots,s_{d-1}).
\]
In group $c$ use the columns $s\in Q$ with
$\beta_c(s)=\epsilon_0+L(s)$. Take $\sigma_c(i)=h_c(i)+1\bmod d$,
where the addition is performed before reduction modulo $d$.
For $j=\sigma_c(i)$ the site is $L(s-e_j)$.

If $s-e_j\in Q$ use the private label $(c,s-e_j)$ of weight
$-u(s-e_j)$. Every such label is read at least in local row zero.
By downward closure the other possibility is $j>0$, $s_j=0$ and $s-e_j\in F_j$. Identify the $d$ faces within
each set of Lemma~\ref{lem:cliques} by deleting the fixed coordinate
$-1$ and keeping the other coordinates in order. Give the common label
the weight $v_j(s-e_j)$. These weights agree by symmetry.
The exponent $m_\ell=\|L(s-e_j)\|^2$ also agrees, since
the sum and the sum of squares are invariant under rearrangement.

There are $C(d-1)/d$ distinct shared faces, and each injects
into $Q$ by replacing $-1$ by zero. Put $m_*=\max m_\ell$. We have
\begin{align}
 |\mathcal L|&\le 2n_0,\qquad m_*\le 2d^2M^2,\qquad
                  \sum_\ell|w_\ell|\le4C,\label{eq:sizebox}\\
 \sum_\ell w_\ell
  &\le -C(1-5/h)+\frac{C(d-1)}d(1+2/h)
                \le-\frac{93C}{100d}.\label{eq:negbox}
\end{align}
Here $\sum |u|\le1+5/h$ follows by subtracting the signed mass
from twice the positive mass.

\subsection{Charging the error by its location}

A uniform error charge at every label would grow with the volume
of a box. The residual weight $\mathcal R$ allows us to use its
total mass instead. For each label set
\[
 b_\ell=\sum_{(i,c,s):\ \ell(i,c,s)=\ell}\mathcal R(s).
\]
Then $\sum_\ell b_\ell\le Cd^2$ and $b_\ell\le d^2$.
Choose the parameters in \eqref{eq:operator} and \eqref{eq:witness} as
\begin{align}
 q&=1+\frac{1}{1000d(1+m_*)},&
 \tau&=\frac{1}{100d^3D_*},&
 T&=2+\left\lceil\tau^{-2}+\frac{8d^3}{1-q^{-4}}\right\rceil ,
 \label{eq:T}\\
 \delta_\ell&=\frac1{100 n_0}+2D_*d\,\tau^2 b_\ell,&
 \mu&=4D_*d^2 .\label{eq:B}
\end{align}
We have $q^{2m_*}\le \exp(1/(500d))
\le 1+1/(100d)$, so Lemma~\ref{lem:ppt} applies.
Also $\sum_\ell\delta_\ell\le 1/50+C/(5000d^3D_*)$.
Equations~\eqref{eq:pairR}, \eqref{eq:sizebox} and \eqref{eq:negbox} therefore give
\begin{equation}\label{eq:negative}
                    \Tr(JR)<-C/(2d).
\end{equation}

To see strict block positivity on matrices of rank less than $d$,
apply the last part of Section~\ref{sec:common}, setting every
discarded boundary reading to zero. Squaring \eqref{eq:resbound}
and using Cauchy--Schwarz gives
\[
 \sum_c\mathcal R[r_c]\le
       2d^2\|Y\|_F^2+2d\tau^2\sum_\ell b_\ell|f_\ell|^2,
\]
since each $\mathcal R(s)\le d$. Summing the box estimate counts
each private label once. Each boundary charge is nonnegative
and is used at most once. Hence
\[
   \sum_\ell w_\ell|f_\ell|^2\ge -D_*\sum_c\mathcal R[r_c].
\]
By \eqref{eq:pairX} and \eqref{eq:B},
\[
      \langle X,JX\rangle\ge
      \frac{\|f\|_2^2}{100 n_0}+2D_*d^2\|Y\|_F^2 .
\]
This proves $\SN(R)=d$. In view of Lemma~\ref{lem:ppt} and
invariance of separability under partial transposition,
$\SN(R^\Gamma)=2$.

\section{Stability and short rational descriptions}\label{sec:stability}

To remove the restriction to powers of two we compress the first
factor. A projection of codimension $a$ on that factor decreases
Schmidt number by at most $a$~\cite{CYT}. We will need a witness
after projection with a controlled norm. The following direct
construction gives this and preserves the detection gap.

\begin{lemma}\label{lem:lift}
Suppose $A\succ0$ on $\C^D\otimes\C^n$ and $J$ is
$(D-1)$-block-positive. Let $P$ retain the first $d$ rows,
$2\le d\le D$. Set
\[
 S=PAP^*,\qquad L=AP^*S^{-1},\qquad J_d=L^*JL .
\]
Then $J_d$ is $(d-1)$-block-positive,
$\Tr(J_dS)\le\Tr(JA)$ and
\[
 \|J_d\|_{\rm op}
 \le \|J\|_{\rm op}\|A\|_{\rm op}/\lambda_{\min}(S).
\]
If the quadratic form of $J$ on matrices of rank at most $D-1$
dominates $\eta$ times their squared norm for some $\eta>0$,
the same constant works for $J_d$ on matrices of rank at most $d-1$.
\end{lemma}

\begin{proof}
Since $PL=I$, applying $L$ to a matrix leaves the first $d$ rows
unchanged and appends $D-d$ rows. This gives both rank and norm
claims for vectors. Moreover
\[
 A-LSL^*=A^{1/2}(I-Q)A^{1/2},\qquad
 Q=A^{1/2}P^*S^{-1}PA^{1/2}.
\]
Here $Q$ is an orthogonal projection. The positive difference
is annihilated by $P$, hence has nonnegative pairing with $J$,
as every vector in its range has rank at most $D-d$.
Also $\lambda_{\min}(S)LL^*\preceq LSL^*\preceq A$, giving
the required operator norm bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For the requested row dimension $d\ge3$ let $D$ be the least
power of two at least $d$. Use Sections~\ref{sec:box}
and~\ref{sec:groups} in dimension $D$, and set
\[
            N(d)=D\cdot D!\, |Q|,\qquad N_+(d)=D\cdot D!\,M^{D-1}.
\]
The growth estimates follow from $D<2d$ and \eqref{eq:cardQ}.
Write $\nu=\max\{n,N_+(d)\}$. For any $n\ge N(d)$
include the constructed matrix space into $D$ by $n$ matrices
by appending zero columns. Extend the operator $R$ by zero
and use \eqref{eq:witness} with the same penalties, so $J$
acts as $\mu I$ on the extra coordinates. The estimates on row
relations are unchanged. In particular~\eqref{eq:negative} holds
and $R^\Gamma\in\mathcal S_2$.

Here are explicit bounds with slack. We have
$M\ge(100D)^{12}$, $D_*\le M^3$, and $1-q^{-4}\ge q-1$
for our $q$. By \eqref{eq:sizebox} and \eqref{eq:T},
$T\le M^8$. Indeed $\tau^{-2}\le10^4D^6 M^6$ and
$8D^3/(1-q^{-4})\le 24000D^6 M^2$. Hence
\[
 \|V\|_{\rm op}\le\sqrt D\,T^{D-1}\le \nu^9,\qquad
 \|R\|_{\rm op}\le \nu^{19},\qquad \|J\|_{\rm op}\le \nu^5 .
\]
Here $\nu\ge M^{D-1}$. The last bound follows from $\|V^+\|_{\rm op}\le1$,
\eqref{eq:sizebox} and \eqref{eq:B}. On matrices of rank
less than $D$ the quadratic form of $J$ is at least $\nu^{-20}$
times the squared Frobenius norm, by orthogonality of $Vf,Y$
and the last estimate of Section~\ref{sec:groups}.

Set $t=\nu^{-9}$, $A=R+tI$ and use Lemma~\ref{lem:lift}.
We have $|\Tr(tJ)|\le \nu^{-2}$, so
\[
 \Tr(J_dS)<-1,\quad
 \|S\|_{\rm op}\le \nu^{20},\quad \|J_d\|_F\le \nu^{35},\quad
 S\succeq tI,\quad S^\Gamma-tI\in\mathcal S_2 .
\]
For the last statement we used that partial transposition commutes
with real coordinate compression and that local projections cannot
increase Schmidt number.

Round the entries of $J_d$ to multiples of $\nu^{-29}$, preserving
symmetry, to give $\widehat J$. The Frobenius error is at most
$\nu^{-27}$ since the order of the matrix is $dn\le\nu^2$. Thus $\widehat J$ remains strictly $(d-1)$-block-positive
and $\Tr(\widehat J S)<-1+\nu^{-6}$, since
$\|S\|_F\le \nu^{21}$. For every Hermitian $E$ with
$\|E\|_F\le \nu^{-38}$ the pairing of $\widehat J$ with $S+E$
is still negative. In the same ball, $S+E$ is positive definite.
The matrix $tI+E^\Gamma$ is strictly diagonally dominant with positive
diagonal, since $\|E^\Gamma\|_F=\|E\|_F$ and its perturbation
has absolute row sums at most $\nu\|E\|_F$.
The two-coordinate decomposition from Lemma~\ref{lem:ppt}
gives $(S+E)^\Gamma\succ0$ and $(S+E)^\Gamma\in\mathcal S_2$.
The two Schmidt numbers are therefore $d$ and two.

Round $S$ symmetrically to multiples of $\nu^{-42}$ to obtain
$\widehat S$. Its error is at most $\nu^{-40}$, and
$0<\Tr\widehat S\le \nu^{22}$. Set
$\rho=\widehat S/\Tr\widehat S$. Every Hermitian perturbation of
$\rho$ of Frobenius norm at most $\nu^{-61}$ gives, after multiplying
back by $\Tr\widehat S$, an error from $S$ of at most
$\nu^{-40}+\nu^{-39}<\nu^{-38}$. This proves the required stability.
In particular the rational witness $\widehat J$ detects a whole ball
of PPT operators and is indecomposable.

The rounded state and witness have numerators and denominators
of $O(\log \nu)$ bits per entry. By \eqref{eq:cardQ}, this is
$O(\log n\log d)$ in general and $O(\log n)$ for $n\ge N_+(d)$.
Both matrices can be computed in time polynomial in $n$ in ordinary
bit arithmetic. Indeed the number of length tuples is
$(GK)^{D-1}\le (H B^G)^{D-1}\le n$ in the notation of
\eqref{eq:scales}. Also $M\le n^{48}$, since $K\le48(D-1)$ and
$n\ge(H B^G)^{D-1}$. Retained boxes can be enumerated separately
and their union formed by eliminating duplicates. The largest exponent in the rational
geometric weights is at most $M$ and that in $q^{2m_\ell}$ is at
most $4D^2 M^2$. All products and sums before matrix inversion have
polynomially many factors or summands of polynomial bit length,
by the displayed formulas. The matching lists use at most
$D\cdot D!$ sets. The inverses in \eqref{eq:witness} and
Lemma~\ref{lem:lift} are rational inverses of matrices of polynomial
order and entry size, so exact elimination and rounding have the
same polynomial time bound.
\end{proof}

\subsection{Other pairs of Schmidt numbers}

Wu and Peng~\cite[Section~9]{WP} classified the possible pairs for
sufficiently many columns by projection and direct sum. We give
the corresponding quantitative conclusion for the entangled pairs.

\begin{corollary}\label{cor:pairs}
Let $d\ge3$ and $n\ge2N(d)$. For every $2\le r,s\le d$ there
is a real rational state on $\C^d\otimes\C^n$ such that throughout
the Hermitian Frobenius ball of radius $\nu^{-67}$ the operator
and its partial transpose are positive definite and have Schmidt
numbers $r$ and $s$, respectively. Here $\nu=\max\{n,N_+(d)\}$.
\end{corollary}

\begin{proof}
Take $\rho$ from Theorem~\ref{th:main} on $d$ rows and
$\lfloor n/2\rfloor$ columns. Write $A_j$ for its compression to
the first $j$ rows. Include $A_r$ and $A_s^\Gamma$ by zero extension
on disjoint column intervals of the larger space, and put
\[
              Z=A_r\oplus A_s^\Gamma+\nu^{-64}I .
\]
Normalize $Z$ by its trace. For a perturbation of the normalized
state with norm at most $\nu^{-67}$, multiply back by $\Tr Z\le3$,
obtaining $Z+F$ with $\|F\|_F\le3\nu^{-67}$. The term
$\nu^{-64}I+F$ and its partial transpose are strictly diagonally
dominant with positive diagonal, hence positive definite and in
$\mathcal S_2$. The two Schmidt numbers of $Z+F$ are consequently
at most $r,s$ in the stated order.

Compress $Z+F$ to the first interval and the first $r$ rows.
The result is the compression of $\rho$ with a perturbation that
extends by zero to the size of $\rho$ with norm at most
$\nu^{-63}+3\nu^{-67}<\nu^{-61}$. Theorem~\ref{th:main} applies
at this width. Lemma~\ref{lem:lift} with the detecting witness
shows that the compression has Schmidt number $r$. Apply the
same argument to $(Z+F)^\Gamma$ on the second interval and the
first $s$ rows. Since local projections do not increase Schmidt
number, both upper bounds are attained.
\end{proof}

\section{Small constructions with different degrees}\label{sec:finite}

We next prove Theorem~\ref{th:finite}. On a simplex, a group of
smaller degree has fewer boundary sites and fewer columns. Our
examples place smaller groups at both ends of an interval. We
match their sites with selected sites in their larger neighbors.
For four rows, varying the scale of each variable from group to
group is important. It reduces the amount paid for the faces
that extend past the ends of the interval.

\subsection{The local inequality and the cost of a shared label}

For $k\ge1$ let $\mathcal P_d(k)$ be the weak compositions of $k$
into $d$ parts, indexed from zero. In group $c$ use columns
$\beta\in\mathcal P_d(k_c)$, with $\beta_c(\beta)=\beta$,
$\sigma_c(i)=i$ and $h_c(i)=ci$. A site $s=\beta-\epsilon_i$
is either private, in $\mathcal P_d(k_c-1)$, or has $s_i=-1$,
with all remaining entries nonnegative. Every private site has
$d$ readings. Each boundary site has a single reading.

Give the sites of one group real weights $w_{c,s}$, nonnegative
on the boundary. We require the implication
\begin{equation}\label{eq:localimp}
 \left(\sum_{i=0}^{d-1} a_i f_{\beta-\epsilon_i}=0
       \text{ for all }\beta\in\mathcal P_d(k_c)\right)
      \Longrightarrow\quad
                 \sum_s w_{c,s}|f_s|^2\ge0
\end{equation}
for all nonzero complex $a$ and all complex data $f$.
Give each boundary site on face $i$ a slot $r$, distinct within
the face. Its global label is $(t,r)$ with $t=c+i$.
When $c+i=c'+j$ for different groups, the left side of
\eqref{eq:cross} equals $(i-j)^2$. The global weight is the
largest weight at this label. Private sites have separate labels
with unchanged weights. Section~\ref{sec:common} explains why a
maximum covers all retained readings of a shared label.
We use $m_\ell=\|s\|^2$ on private sites. The common boundary
exponents are $10$ in three rows and $26$ in four, since
$\|s\|^2\le k_c^2+1$ there.

\subsection{Seven groups in three rows}

Take $(k_0,\ldots,k_6)=(2,3,3,3,3,3,2)$, for a total of
$2\cdot6+5\cdot10=62$ columns. Delete $-1$ from a boundary
site and write the remaining entries, in order, as $(k_c-b,b)$.
Assign slot $r=b$ except that $b=2$ takes slot $3$ for $k_c=2$.
This matches the endpoints of the shorter edge to those of the
longer one.

In the next two arrays the unit is $10^{-5}$. Private sites are
listed in decreasing lexicographic order in group $c$. Each
boundary site uses the displayed weight at its global label.
Dashes denote unused entries.
\begin{center}
\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$c$&\multicolumn{6}{c}{Private weights}\\
\midrule
0&$-2289$&$-2184$&$-1994$&---&---&---\\
1&$-3059$&$-1853$&$-1734$&$-3784$&$-1779$&$-2516$\\
2&$-3470$&$-2436$&$-2385$&$-4828$&$-2302$&$-3094$\\
3&$-3563$&$-2624$&$-2728$&$-5138$&$-2639$&$-3408$\\
4&$-3251$&$-2307$&$-2381$&$-4830$&$-2493$&$-3377$\\
5&$-2655$&$-1832$&$-1699$&$-3776$&$-1852$&$-3056$\\
6&$-1824$&$-2080$&$-2350$&---&---&---\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}{@{}crrrr@{}}
\toprule
$t\backslash r$&0&1&2&3\\
\midrule
0&1389&728&---&1004\\
1&3828&1503&1290&2341\\
2&5256&2121&1964&3563\\
3&5886&2656&2669&4843\\
4&5701&2919&2925&5600\\
5&4917&2642&2637&5825\\
6&3695&2007&2126&5283\\
7&2441&1338&1519&3790\\
8&916&673&---&1374\\
\bottomrule
\end{tabular}
\end{center}
The $36$ private and $34$ shared labels give
$\sum w_\ell=-201/10^5$ and $\sum|w_\ell|=198939/10^5$.

Here is the integer certificate for \eqref{eq:localimp}. We use the
change of variables of Wu and Peng~\cite[Section~6]{WP} and a
tensor product Bernstein test on a square. Choose a pivot $p$ with
$|a_p|=\max|a_i|=1$ after normalization, and denote the remaining
indices in order by $i,j$. First assume the coefficients are nonzero.
Write $f_s=a^s h_s$, so the equations for $h$ have all coefficients
one. Treat the entries $h_{\beta-\epsilon_p}$ as dependent, solving
in decreasing order of $\beta_p$. Indeed any dependent entry on the
right has column $\beta-\epsilon_l+\epsilon_p$ for some $l\ne p$,
with larger pivot coordinate. Thus $h_s=D_s^{\mathsf T}z$ for
integer columns $D_s$ and the vector $z$ of free entries.
For $x=|a_i|^2$, $y=|a_j|^2$, multiply the desired inequality by
$10^5 xy$. It suffices to prove
\[
 \sum_s 10^5 w_{c,s} x^{s_i+1}y^{s_j+1}D_sD_s^{\mathsf T}
               \succeq0\qquad (0\le x,y\le1).
\]
The case of zero coefficients follows by continuity with the
free entries of the original $f$ held fixed. The recursion for
$f$ divides only by the nonzero pivot.

Use degree $m=k_c+1$ in each variable. For a monomial $x^u$
the coefficient of $\binom ma x^a(1-x)^{m-a}$ in its Bernstein
expansion is $\binom au/\binom mu$. This follows by the binomial
theorem, taking $\binom au=0$ for $a<u$. Use the product rule
for the two variables and multiply every matrix by
$\operatorname{lcm}_{0\le u\le m}\binom mu$ squared to clear
denominators. Positive semidefinite coefficient matrices certify
the whole square, since the basis functions are nonnegative.

When the test fails, bisect the rectangle, alternating the $y$ and
$x$ directions starting with $y$. For a list of coefficients in
the chosen coordinate form successive adjacent averages down to
one entry. The left ends of the lists give the first child's
coefficients, and the right ends in reverse order give the second
child's. This is the Bernstein subdivision identity, obtained by
substituting $x/2$ and $(1+x)/2$ in the one-variable basis.
Multiplying both lists by $2^m$ keeps them integral.
At a positive pivot $a$, use the Schur complement in the form
$(aF-vv^{\mathsf T})/b$, where $F$ is the remaining principal
block, $v$ the remaining pivot column and $b$ the previous positive
pivot, initially one. Every division is checked for zero remainder.
A zero pivot is accepted only on a zero row. The accompanying
program checks all $21$ group and pivot choices. It ends with
$653$ rectangles at depth at most $12$, with $15\,317$ coefficient
matrices on the accepted rectangles.

\subsection{Matching scaled faces in four rows}

We use the two symmetric local inequalities of Wu and Peng
\cite[Sections~5--6, Lemma~7]{WP}. For either degree form a
partition from the positive entries of $s$ in decreasing order,
and denote the original local weight by $w^0_s$. In degree four
the private partitions $3,21,111$ have weights $-995,-493,-335$.
The boundary partitions $4,31,22,211$ have weights
$1500,670,520,345$. In degree five the private partitions
$4,31,22,211,1111$ have weights $-6047,-2708,-2142,-1321,-869$,
and the boundary partitions $5,41,32,311,221$ have weights
$9835,4036,2841,1761,1334$.

For each group take a positive tuple $g_c$ and an integer $\alpha_c$
as in Table~\ref{tab:g}. Define
\[
      w_{c,s}=\frac{\alpha_c}{10^8}
             \frac{w_s^0 g_c^s}{\sum_{u\ {\rm private}} |w^0_u| g_c^u}.
\]
The old implication applied to $g_c^{s/2} f_s$ with row
coefficients $\sqrt{g_{c,i}}a_i$ gives \eqref{eq:localimp},
since each equation acquires the factor $g_c^{\beta/2}$.
This use of the two previous local inequalities is the only
four-row positivity input.

\begin{table}[htbp]
\centering
\caption{Degrees, private masses in units of $10^{-8}$ and coordinate scales.}
\label{tab:g}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$c$&$k_c$&$\alpha_c$&$g_{c,0}$&$g_{c,1}$&$g_{c,2}$&$g_{c,3}$\\
\midrule
0&4& 557467&100000&83209&70680&60645\\
1&4& 904533&100000&90202&76624&66018\\
2&4& 1284541&100000&90288&78353&70065\\
3&5& 2082127&100000&93914&86720&78209\\
4&5& 2504157&100000&95684&90044&81484\\
5&5& 3067117&100000&96743&92565&86530\\
6&5& 3445571&100000&97274&93971&88320\\
7&5& 3831262&100000&98074&95172&90438\\
8&5& 4184207&100000&98211&96137&92529\\
9&5& 4461452&100000&98391&97079&93394\\
10&5& 4727919&100000&99262&97457&94547\\
11&5& 4942484&100000&99287&97452&95932\\
12&5& 5121959&100000&99277&97679&97433\\
13&5& 5317173&100000&99676&98970&97142\\
14&5& 5358631&100000&99230&97396&99676\\
15&5& 5358631&99230&97396&99676&100000\\
16&5& 5277779&96862&99129&99343&100000\\
17&5& 5087439&97111&97396&99230&100000\\
18&5& 4891608&95441&97377&99284&100000\\
19&5& 4614207&93752&97013&98871&100000\\
20&5& 4320660&92404&96654&98244&100000\\
21&5& 4023183&91136&95963&97994&100000\\
22&5& 3655834&89457&94172&97531&100000\\
23&5& 3228139&87011&92118&96849&100000\\
24&5& 2652379&81577&89840&95683&100000\\
25&5& 2189095&78246&87011&93494&100000\\
26&4& 1364463&70143&78081&89777&100000\\
27&4& 961232&66671&76014&90185&100000\\
28&4& 584748&60847&71088&82996&100000\\
\bottomrule
\end{tabular}
\end{table}

Sort each face by decreasing weight, breaking ties by increasing
lexicographic order of $s$. Use the positions starting at zero
as slots. This minimizes the total of the maxima for each $t$.
Indeed for any threshold $b>0$ the number of slots with maximum
at least $b$ is at least the largest count above or at $b$ on
a single contributing face. Sorting attains this lower bound for
every $b$. Integration in $b$ gives the claim.

There are $6\binom73+23\binom83=1498$ columns, $925$ private
and $636$ shared labels. For a short arithmetic check, the weights
in the table give
\begin{equation}\label{eq:arithmetic}
 \sum_c\alpha_c=99\,999\,997,\qquad
 \sum_{\ell\ {\rm shared}}\left\lceil10^{10} w_\ell\right\rceil
                                      =9\,999\,004\,442.
\end{equation}
These sums can be computed using integers throughout by multiplying
each numerator and its normalizing sum by $\prod_i g_{c,i}$
before comparison. In particular
$\sum w_\ell\le-995258/10^{10}$.

\subsection{From the local tests to strict witnesses}

For both examples we have
\[
 \sum_\ell w_\ell\le-9.5\cdot10^{-5},\qquad
 \sum_\ell|w_\ell|\le2.1,\qquad
 |w_\ell|, |w_{c,s}|\le1 .
\]
Take
\[
 q=1+10^{-9},\quad \tau=10^{-24},\quad T=10^{50},
 \quad\delta_\ell=10^{-10},\quad \mu=10^{22}.
\]
Since $q^{52}\le1+10^{-7}$ and $1-q^{-4}\ge10^{-9}$,
Lemma~\ref{lem:ppt} applies. By \eqref{eq:pairR},
\[
       \Tr(JR)\le -9.5\cdot10^{-5}+2.1\cdot10^{-7}
               +6000(1+10^{-7})10^{-10}<-9\cdot10^{-5}.
\]

Take $X=Vf+Y$ of rank less than $d$, with the row relation
and truncation of Section~\ref{sec:common}. Set the discarded
boundary readings to zero. The vector of local site values,
concatenated over all groups, has norm at most $2\|f\|_2$.
By \eqref{eq:resbound} each residual has modulus at most
$4b$, where $b=\|Y\|_F+\tau\|f\|_2$. In each group take a pivot of
modulus one and correct the dependent coordinates as in the three-row
recursion, leaving the free coordinates fixed. Each step uses at
most three corrections at strictly larger pivot coordinate, and
there are at most six levels. Thus a correction has modulus at most
$4(1+3+\cdots+3^5)b=1456b$. There is one dependent coordinate
per column, so their total correction has norm at most $60000b$.

The corrected values satisfy \eqref{eq:localimp}. Restoring
the original local values changes the sum of quadratic forms by
at most
\[
  4\|f\|_2\cdot60000b+60000^2 b^2
      \le5\cdot10^{-11}\|f\|_2^2+10^{21}\|Y\|_F^2 .
\]
For example $240000\|f\|_2\|Y\|_F$ is bounded by
$3\cdot10^{-11}\|f\|_2^2+4.8\cdot10^{20}\|Y\|_F^2$.
Every retained boundary reading is covered by its global weight,
so \eqref{eq:pairX} gives strict block positivity.

Finally $\|J\|_{\rm op}\le10^{22}$. Adding $10^{-32}I$ to $R$
increases the pairing by at most $6\cdot10^{-7}$. Normalize
by the trace. For any additional columns extend the original
$R$ by zero and $J$ by $\mu I$ as in Section~\ref{sec:stability},
using $10^{-32}n_0/n$ in place of $10^{-32}$ for original width
$n_0$ and enlarged width $n$. This proves Theorem~\ref{th:finite}.

\section*{Verification}

The accompanying file \texttt{verify.py} uses integer and rational
arithmetic. It certifies the three-row rectangles, computes
\eqref{eq:arithmetic}, and checks both finite constructions by
enumerating their labels and the nonzero entries after partial
transposition. For four rows the two cited local inequalities are
inputs. The program also tests the permutations of
Lemma~\ref{lem:cliques} through $d=256$ and all their simultaneous
relabellings through $d=8$. The general theorems use the proofs
above, independently of these permutation tests.

\section*{Acknowledgment}

I asked that recent work on open problems be examined for further
results beyond the range already established. I thank Astra, an AI assistant
from OpenAI, for selecting this problem, developing the proofs,
writing and running the verification program and drafting this paper.


\begin{thebibliography}{9}
\setlength{\itemsep}{1bp}

\bibitem{CYT}
L. Chen, Y. Yang and W.-S. Tang,
\href{https://doi.org/10.1007/s11128-016-1501-y}{Schmidt number
of bipartite and multipartite states under local projections},
\emph{Quantum Inf. Process.} \textbf{16} (2017), 75.

\bibitem{JL}
N. Johnston and B. Lovitz,
\href{https://arxiv.org/abs/2609.11849}{PPT states of almost maximal Schmidt number},
arXiv:2609.11849, 2026.

\bibitem{KG}
R. Krebs and M. Gachechiladze,
\href{https://doi.org/10.1103/PhysRevLett.132.220203}{High Schmidt
number concentration in quantum bound entangled states},
\emph{Phys. Rev. Lett.} \textbf{132} (2024), 220203.
\href{https://arxiv.org/abs/2402.12966}{arXiv:2402.12966}.

\bibitem{WP3}
P. Wu and Q. Peng,
\href{https://doi.org/10.5281/zenodo.25695048}{Full Schmidt number for PPT states with one qutrit},
Zenodo, 2026.

\bibitem{WP}
P. Wu and Q. Peng,
\href{https://doi.org/10.5281/zenodo.25704787}{PPT states of maximal
Schmidt number $d$ in $d\times N(d)$ for every $d\ge3$},
Zenodo, 2026.
\href{https://github.com/zxcipo753/ppt-entangled-states-maximal-schmidt-number-all-dimensions/blob/99b20696f69d72adae715aaa98481ddc128471a3/main.tex}{Version 1.1.1}, 2 January 2027.
\end{thebibliography}
\end{document}